\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.92in,bottom=.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfauthor={Eric Dwares},pdftitle={The covering number C(15,8,4) is 30}]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\begin{document}
\begin{center}
{\LARGE The covering number $C(15,8,4)$ is $30$\par}
\medskip
{\large\href{https://orcid.org/0009-0003-5827-8056}{Eric Dwares}\par}
\smallskip
{\small 21 December 2026\quad$\cdot$\quad Version 1.0}
\end{center}
\begin{center}\textbf{Abstract}\end{center}
\vspace{-.6em}
\begin{quotation}
\noindent
We give a computer-assisted proof that $C(15,8,4)=30$. In a putative
29-block covering, suppose two points of minimum degree occur together
seven times. The quadruples missed by their two links require at least
50 point incidences in the six remaining blocks, which supply only 48.
Otherwise each block must contain one or five points of minimum
degree. Counting incidences with these points modulo four gives a
contradiction.
\end{quotation}

\section{Construction and degree constraints}

Write $C(v,k,t)$ for the minimum number of $k$-subsets (blocks) of a
$v$-set needed to cover all its $t$-subsets. The recorded bounds are
$29\le C(15,8,4)\le30$~\cite{table}. The upper bound appears in the
1995 tables of Gordon, Patashnik and Kuperberg~\cite{gkp}.
Radziszowski's result $C(14,7,3)=15$ gives the lower bound
$\ceil{15\cdot15/8}=29$ by counting blocks through each point~\cite{ljcr}.

\begin{theorem}
$C(15,8,4)=30$.
\end{theorem}

\noindent
The covering below is from the La Jolla Covering Repository via~\cite{table}.
Each string gives one block, with $\mathtt A,\ldots,\mathtt F$ denoting
$10,\ldots,15$. Counting directly gives 818, 361, 184 and 2 quadruples
of multiplicities one through four, accounting for all $\binom{15}4=1365$.
\begin{center}\ttfamily
12345678 \quad 12346DEF \quad 12349ABC \quad 123679CD \quad 12569ADE \\
1256BCEF \quad 12789ACF \quad 1278BCDE \quad 134569AF \quad 13457ACE \\
13579BDF \quad 13689ABE \quad 1368ACDF \quad 14589CDE \quad 1458ABEF \\
14679CEF \quad 1467ABDE \quad 23589CEF \quad 2358ABDE \quad 2367ABEF \\
245679BE \quad 2457ACDF \quad 24689BDF \quad 2468ACDE \quad 3456BCDE \\
34789ADE \quad 3478BCEF \quad 35678DEF \quad 39ABCDEF \quad 56789ABC
\end{center}

Suppose there are 29 blocks. We count repeated blocks separately, so a
smaller covering could be padded to this size. Deleting $x$ from the
blocks through it gives a \emph{link} of seven-sets covering every
triple on the other fourteen points. By Section~2 the degree $d(x)$ is
at least 15 and the multiplicity $\lambda(x,y)$ of every pair is at
least seven. Call a point of degree 15 a \emph{minimum}. Since
$29\cdot8=15\cdot15+7$, at least eight points are minima.

For any minimum $x$,
\[
 \sum_{y\ne x}(\lambda(x,y)-7)=15\cdot7-14\cdot7=7.
\]
If two minima meet seven times, we use their two links in Section~3.
Otherwise each of the at least seven other minima contributes at
least one to the sum. The total is seven, so there are exactly eight
minima. Each meets the other seven eight times apiece and each
remaining point seven times.
Section~4 rules out this case.

\newpage
\section{Enumerating the links}

Following the minimum-degree link method of Gippini
Requeijo~\cite{gip}, we mark a point of minimum degree within a link.
We also verify $C(14,7,3)\ge15$ to keep the proof self-contained.

Consider any family of seven-sets covering the triples on fourteen
points. Each pair occurs at least $\ceil{12/5}=3$ times. Each point
therefore occurs at least $\ceil{13\cdot3/6}=7$ times. There are at
least fourteen rows. With fourteen rows every point has degree seven.
With fifteen rows some point still has degree seven, since
$15\cdot7<14\cdot8$.

\lead{Seven rows through a marked point}
Mark any such point $y$ and delete it from its seven rows. The resulting
family $A$ consists of seven six-sets covering the pairs on a set $V$
of thirteen points. For $i\in V$, let $A_i$ be the set of row indices
containing $i$. The columns $A_i$ intersect pairwise, every row has
size six and $a_i=|A_i|\ge3$. Hence
\[
  \sum_{i\in V}(a_i-3)=42-39=3.
\]
The sizes greater than three are thus $(6)$, $(5,4)$ or $(4,4,4)$.

First choose the columns larger than three. They intersect automatically.
By permuting the rows we can fix one largest column to an initial
segment. Enumerate the others as sets of row indices, allowing repeats.
Fill the remaining row sizes with columns of weight three. If a row
needs $s>0$ more entries, choose a multiset of $s$ triples of row indices
containing that row and meeting every previous column. Every completion
specifies exactly such a multiset. No future triple may use this row.
Discard negative row demands and demands exceeding the number of
unplaced columns.

For both the initial and completed arrays take the least sorted list
of column masks over all $7!$ row permutations, encoding $S$ by
$\sum_{r\in S}2^r$ with indices starting at zero. The three size lists
give respectively $1,3,14$ initial classes and $0,1,5$ completed classes.

\lead{Extending a marked point}
For a fixed labeled representative $A$, an extension $B$ is a multiset
of $h$ seven-sets avoiding $y$, with $h=7$ or $8$. We ignore only
the order of these $h$ rows. Generate the column supports $B_i$ so that
$f_i=a_i+|B_i|\ge7$. Try every subset of points having $f_i=7$,
placing those columns first. The others have $f_i\ge8$ and the total
$\sum_i |B_i|$ must be $7h$. Each row of $B$ has size seven.
Discard a partial row if it is too full or cannot reach seven.
Among rows with equal prefixes, put ones first in the next column.
This sorts the rows for a fixed point order and loses no extension.

For each $i\ne j$, require
$e_{ij}=|A_i\cap A_j|+|B_i\cap B_j|-3\ge0$.
The sum over $j\in V\setminus\{i\}$ is $6f_i-39-(a_i-3)$, since
the pair with $y$ accounts for $a_i-3$ of the excess. No partial
sum may exceed this value. For each triple $\{i,j,k\}\subseteq V$
missed by $A$, require $B_i\cap B_j\cap B_k\ne\varnothing$.
This covers all triples on $V$. Those through $y$ are covered
because $A$ covers every pair on $V$.

For $h=7$ none of the six arrays admits an extension. This proves
the degree bound of Section~1. For $h=8$ there are 231,152 extensions
in total. Both remaining sections use this list.

\newpage
\section{Two minima meeting seven times}

Let $x,y$ be such minima and $V$ the other thirteen points.
Delete $x,y$ from the rows that meet at least one of them. There are seven common rows $A$, eight rows $B$ through
$x$ alone and eight rows $C$ through $y$ alone. The remaining
$29-(15+15-7)=6$ blocks lie in $V$. The triples on $V$ are covered by $A\cup B$ and also
by $A\cup C$. Both $B$ and $C$ therefore appear in the list of
extensions for the same $A$.

\lead{Counting the remaining incidences}
Let $\mathcal U$ be the family of quadruples in $V$ contained in no
row of $A\cup B\cup C$. For distinct $i,j\in V$, define
\[
 s_{ij}=\left|\bigcup_{\substack{Q\in\mathcal U\\\{i,j\}\subseteq Q}}
                 (Q\setminus\{i,j\})\right|,\qquad
 p_{ij}=\ceil{\frac{s_{ij}}6},\qquad
 d_i=\ceil{\frac{1}{7}\sum_{j\ne i}p_{ij}}.
\]
Here $s_{ij}$ counts distinct points accompanying the pair in a missed
quadruple. A block through $i,j$ supplies at most six such points,
so the pair must occur in at least $p_{ij}$ remaining blocks.
Each remaining block through $i$ supplies seven pairs at $i$.
It follows that at least $d_i$ of the remaining blocks contain $i$.
We must therefore have
\[
                        D=\sum_{i\in V}d_i\le 6\cdot8=48.
\]

\lead{Which pairings suffice}
Use the permutations of $V$ preserving the multiset of rows of $A$.
To generate these, permute the seven rows and match the resulting
columns to the original columns in every possible way, including all
bijections within equal-support classes. Represent each extension
by its sorted list of row masks, retaining repetitions.

Keep the least $B_0$ in each orbit for the first side. If $g$
takes $B$ to $B_0$, the pair $(B,C)$ is equivalent to $(B_0,gC)$.
Thus we keep every labeled second side, including $B_0$ itself.
The table counts tests, which may be equivalent. Class numbers follow
the lexicographic order of the canonical lists in Section~2.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Class & Extensions & First-side orbits & Pairings & Minimum $D$\\
\midrule
1 & 76,608 & 2,402 & 184,012,416 & 51\\
2 & 38,504 & 2,407 & 92,679,128 & 51\\
3 & 38,504 & 4,813 & 185,319,752 & 50\\
4 & 38,840 & 1,629 & 63,270,360 & 51\\
5 & 0 & 0 & 0 & ---\\
6 & 38,696 & 1,621 & 62,726,216 & 51\\
\midrule
All & 231,152 & 12,872 & 588,007,872 & 50\\
\bottomrule
\end{tabular}
\end{center}
Two tests give $D=50$, 71,656 give $D=51$ and 587,936,214 give $D=52$.
All exceed 48. Both tests attaining 50 leave 233 quadruples uncovered.
Eleven points have $d_i=4$ and two have $d_i=3$. The tests are equivalent under exchange of $x,y$ followed by
$(0\ 1)(2\ 3)(4\ 5)$ on $V$, indexing the sorted columns of class 3
from zero.

\newpage
\section{When every pair of minima meets eight times}

We need one fact about the 15-row triple coverings in Section~2.
\emph{Any two points of degree seven occur together exactly three
times.} Indeed, we may mark either point as $y$. In all 231,152
extensions, every column with $f_i=7$ has $a_i=3$, the number of
rows it shares with $y$.
We check this property only after generating the full list.

Let $M$ be the eight minima. For each block $R$ put $t_R=|R\cap M|$
and $r_R=8-t_R$. Since there are only seven points outside $M$,
$t_R\ge1$. Fix $x\in M$. In its link the seven points outside $M$
all have degree seven, so every pair of them occurs three times.
Counting both incidences and ordered pairs of these points in the link gives
\[
 \sum_{R\ni x} r_R=49,\qquad
 \sum_{R\ni x} r_R^2=49+2\binom72\cdot3=175.
\]
Since $5-t_R=r_R-3$ and $x$ lies in 15 blocks, we obtain
\begin{equation}
 \sum_{R\ni x}(5-t_R)=4,\qquad
 \sum_{R\ni x}(5-t_R)^2=16.\label{local}
\end{equation}

Over all 29 blocks, $\sum_R t_R=8\cdot15=120$ and
$\sum_R t_R^2=120+2\binom82\cdot8=568$. It follows that
$\sum_R(5-t_R)^2=93$. Summing the second identity in~\eqref{local}
over $x\in M$ counts each block $t_R$ times, so
\[
 \sum_R(2-t_R)(5-t_R)^2=2\cdot93-8\cdot16=58.
\]
Only blocks with $t_R=1$ contribute positively, each contributing 16.
There are at least four such blocks. Each uses the entire square sum
in~\eqref{local} at its unique minimum. Thus these minima are distinct
and every other block containing one of them has $t_R=5$. At most
four minima remain, so no block can have $t_R>5$.

Now at each minimum the numbers $5-t_R$ are nonnegative. By~\eqref{local}
the square of their sum equals the sum of their squares, so exactly
one is nonzero and it equals four. Every block meets $M$, hence
$t_R\in\{1,5\}$ for all $R$. But then $\sum_R t_R\equiv29\equiv1\pmod4$,
whereas $120\equiv0\pmod4$. This proves Theorem~1.\hfill$\square$

\lead{Verification}
See the Zenodo supplement, version 1.0
(DOI \href{https://doi.org/10.5281/zenodo.25513102}{\texttt{10.5281/zenodo.25513102}}).
Run \mbox{\texttt{python3 verify.py -{}-cross-check}} with Python 3.10 or later
and GCC (C++17, \mbox{libstdc++}). This compares full extension lists and demand
histograms by class. Both methods share the calculation of $A$ and the
row ordering convention. The SHA-256 digest of \texttt{CODE.sha256}
begins \texttt{a0a36270747e858b}.

\lead{AI assistance}
OpenAI ChatGPT and Codex developed the arguments, wrote and ran the
verification programs and drafted the text. A separate audit using
the same tools suggested the counting argument in Section~4.

\end{document}